\documentclass[11pt]{article}
\usepackage[a4paper,margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{tikz}
\usepackage{xcolor}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={The exact growth rate of binary subsequence covers},pdfauthor={Vamshi Jandhyala}}
\newtheorem{theorem}{Theorem}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{lemma}[theorem]{Lemma}

\theoremstyle{remark}
\newtheorem*{remark}{Remark}
\newtheorem*{example}{Example}

\definecolor{inkblue}{RGB}{40,76,105}
\definecolor{softblue}{RGB}{226,235,243}
\definecolor{rust}{RGB}{153,70,45}

\newcommand{\sub}{\sqsubseteq}

\title{The exact growth rate of binary subsequence covers}
\author{Vamshi Jandhyala}
\date{Preprint v2, December 2026 (v1: 10 October 2026)}

\begin{document}
\maketitle
\vspace{-1.5em}

\begin{abstract}
For $1\le m\le n$ let $H(n,n-m)$ be the least number of binary words of length $m$ such that every binary word of
length $n$ contains one of them as a subsequence. With $M=\max_{0\le r\le1}(1+r)^m(1-r)^{n-m}$ we prove
$M\le H(n,n-m)\le 8mn^2(n+1)M+1$. For $n=3k$ and $m=2k$ this gives $(32/27)^k\le H(3k,k)\le
144k^3(3k+1)(32/27)^k+1$, so the growth rate $\alpha=\lim H(3k,k)^{1/(3k)}$ asked about on MathOverflow in 2013 is
$2^{5/3}/3=1.05826\ldots$, the value of the counting lower bound. More generally, deleting a fraction $x<1/2$ of
the bits leaves $\bigl(2x^x(1-x)^{1-x}\bigr)^{n+o(n)}$ words. We also show $15\le H(15,5)\le16$; the lower bound,
previously 12, is an exhaustive computer search confirmed by a second, independent implementation. The two bounds
on $H(n,n-m)$ and the value of $\alpha$ are checked in the Lean proof assistant.
\end{abstract}

\section{The question}

Take all $2^n$ binary strings of length $n=3k$ and from each delete exactly $k$ bits, choosing the deletions
separately for each string so that as few different strings of length $2k$ remain as possible. How few? The
question was asked on MathOverflow in 2013~\cite{MO}. Stop and try $n=3$ before reading on: every string of length
3 has two equal bits, so deleting the odd one out leaves $00$ or $11$, and two strings suffice.

Write $w\sub x$ when $w$ is a subsequence of $x$, and $H(n,b)$ for the least size of a set $S$ of strings of length
$n-b$ such that every string of length $n$ contains a member of $S$; we say $S$ \emph{covers} length $n$. In
coding-theory terms $S$ is a binary insertion covering code with $b$ insertions~\cite{LRSY21,XSG26}. Lenz,
Rashtchian, Siegel and Yaakobi determined such codes up to a factor $O(b\log b)$ for each \emph{fixed} $b$, and
named the regime $b=\varepsilon n$ as one where much smaller codes should be possible~\cite[Section~VI]{LRSY21}.
This note settles that regime on the exponential scale.

The 2013 discussion found the following~\cite{MO}. Treating blocks separately gives
$H(n_1+n_2,b_1+b_2)\le H(n_1,b_1)H(n_2,b_2)$, so $\alpha=\lim_k H(3k,k)^{1/(3k)}$ exists by Fekete's lemma
(Meyerowitz, Sawin). Small covers give upper bounds: $2^{1/3}$ from $n=3$, $6^{1/9}$ from Goucher's six words for
$n=9$, $10^{1/12}$ from ten words for $n=12$, $17^{1/15}\approx1.2079$ from a seventeen-word cover recorded in the
question, and $16^{1/15}<1.2031$ from the sixteen-word cover of version~1 of this note. On the other side, a word
of length $2k$ is contained in the same number of strings of length $3k$ whatever the word, and counting gives
$\alpha\ge2^{5/3}/3\approx1.0583$ (McKay, Yury). Yury argued, explicitly without proof, that this value should be
the truth; McKay thought it ``most unlikely that this is best possible''. Sawin asked the same question for every
deleted fraction $x$ and noted the corresponding lower bound $\log2+x\log x+(1-x)\log(1-x)$ on the rate.

\begin{theorem}\label{thm:main}
Let $1\le m\le n$ and $g(r)=(1+r)^m(1-r)^{n-m}$. Then $g(r)\le H(n,n-m)$ for every $r\in[0,1]$, and
\[
 H(n,n-m)\ \le\ 8mn^2(n+1)\max_{0\le r\le1}g(r)\;+\;1 .
\]
\end{theorem}

\begin{corollary}\label{cor:alpha}
$(32/27)^k\le H(3k,k)\le144k^3(3k+1)(32/27)^k+1$ for every $k\ge1$. Hence $\alpha=2^{5/3}/3$.
\end{corollary}

\begin{proof}
With $n=3k$, $m=2k$ we have $g(r)=\bigl((1+r)^2(1-r)\bigr)^k$, and
$32/27-(1+r)^2(1-r)=(r-\tfrac13)^2(r+\tfrac53)\ge0$, with equality at $r=1/3$. So $\max g=(32/27)^k$, attained.
Take $3k$th roots: $(32/27)^{1/3}=2^{5/3}/3$.
\end{proof}

\begin{corollary}\label{cor:fraction}
Fix a rational $0<x<1$. Along the $n$ for which $xn$ is an integer,
$H(n,xn)^{1/n}\to 2x^x(1-x)^{1-x}$ if $x<1/2$, and $H(n,xn)^{1/n}\to1$ if $x\ge1/2$.
\end{corollary}

\begin{proof}
Here $\max_r g(r)^{1/n}=\max_r(1+r)^{1-x}(1-r)^x$. For $x<1/2$ the logarithmic derivative
$(1-x)/(1+r)-x/(1-r)$ vanishes at $r=1-2x$, where the value is $(2-2x)^{1-x}(2x)^x$; for $x\ge1/2$ it is
negative on $(0,1)$ and the maximum is $1$, at $r=0$. The polynomial factor in Theorem~\ref{thm:main} disappears
under $n$th roots.
\end{proof}

So the counting bound is the truth for every fraction, and the growth rate is exactly Sawin's lower bound. For
$x\ge1/2$ two words suffice: some bit occurs at least $n/2\ge n-xn$ times, so one of the two constant words is always a
subsequence.

The exact numbers are another matter. The smallest open case of the original question is $n=15$.

\begin{theorem}\label{thm:15}
$15\le H(15,5)\le16$. The sixteen words
\[
\begin{array}{llll}
0000000000 & 0000000011 & 0000111110 & 0011001100\\
0011111111 & 0110000110 & 0110101001 & 0111110000\\
1000001111 & 1001010110 & 1001111001 & 1100000000\\
1100110011 & 1111000001 & 1111111100 & 1111111111
\end{array}
\]
cover length 15, and no proper subset does. No fourteen words of length 10 cover length 15.
\end{theorem}

The upper bound is version~1 of this note; the lower bound is a computer search, described in
Section~\ref{sec:search}. Whether fifteen words suffice is open. Version~1 also showed that no fifteen words closed
under complement and reversal suffice (a certified computation, Section~\ref{sec:search}).

\section{The lower bound}

\begin{lemma}\label{lem:count}
Let $w$ be a word of length $m$, let $N(n,w)$ be the number of binary words of length $n$ that contain $w$, and let
$0\le r\le1$. Then $N(n,w)(1+r)^m(1-r)^{n-m}\le2^n$.
\end{lemma}

\begin{proof}
Write $w=aw'$ and $x=bx'$. If $b=a$ then $w\sub x$ exactly when $w'\sub x'$ (use the first letter of $x$ for the
first letter of $w$); if $b\ne a$ the first letter of $x$ is useless and $w\sub x$ exactly when $w\sub x'$. So
$N(n+1,aw')=N(n,w')+N(n,aw')$, while $N(n,\varnothing)=2^n$ and $N(0,w)=0$ for nonempty $w$. Induction on $n$:
the two terms contribute at most $2^n(1+r)$ and $2^n(1-r)$.
\end{proof}

If $S$ covers length $n$ with words of length $m$, every one of the $2^n$ strings contains some member of $S$,
so $2^n\le|S|\max_wN(n,w)\le|S|\,2^n/g(r)$. This is the lower bound of Theorem~\ref{thm:main}. (The count $N(n,w)$
depends only on $n$ and $m$, as McKay observed; the induction does not need this.)

\section{The upper bound}

Fix an input $x=x_1\cdots x_n$. We find one probability distribution on words of length $m$, the same for every
$x$, under which a random word is a subsequence of $x$ with probability at least $p=1/(8mn^2\max g)$; then about
$n/p$ random words cover everything. The work is in finding many subsequences of $x$ of the
right shape, and for this we scan $x$ from the right.

\subsection{Reset configurations}

A \emph{configuration} is $e=(d_1,\ldots,d_n;\beta)$ with all entries in $\{0,1\}$. Read $d_i=1$ as a
\emph{reset} at position $i$. Its \emph{path} $s_1,\ldots,s_{n+1}$ is defined from the right:
\[
 s_{n+1}=\beta,\qquad s_i=\begin{cases}x_i&\text{if }d_i=1,\\ s_{i+1}&\text{if }d_i=0.\end{cases}
\]
Position $i$ is a \emph{match} if $s_i=x_i$ and a \emph{miss} otherwise; $L(e)$ is the number of matches. A
reset is always a match, and at a miss the path does not change: $s_i=s_{i+1}$. For $0\le r\le1$ give
configurations the product weight
\[
 \nu_r(e)=\tfrac12\,r^{\#\{i:d_i=1\}}(1-r)^{\#\{i:d_i=0\}},
\]
so the resets are independent with probability $r$ and $\beta$ is a fair bit.

\begin{example}
Let $x=0110100$, resets at positions 2 and 5 and $\beta=1$. From the right the path is
$s=(1,1,1,1,1,1,1,1)$: position 5 resets to $x_5=1$, and so on. The matches are positions 2, 3 and 5, so $L=3$.
With resets at 1 and 6 instead, the path is $(0,0,0,0,0,0,1,1)$ and the matches are 1, 4, 6.
\end{example}

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=0.62cm,y=0.62cm,font=\small]
\def\xs{0,1,1,0,1,0,0}
\foreach \v [count=\i] in \xs { \node at (\i,0) {\texttt{\v}}; }
\node[anchor=east] at (0.2,0) {$x$};
\foreach \lab/\p/\res/\ell [count=\r] in {
  {$e$}/{1,1,1,0,0,0,0,0}/{3}/5,
  {$e'$}/{1,1,1,1,1,1,1,1}/{}/3,
  {$\sigma_4(e,e')$}/{1,1,1,0,1,1,1,1}/{3,4}/4} {
  \pgfmathsetmacro{\yy}{-1.3*\r}
  \node[anchor=east] at (0.2,\yy) {\lab};
  \foreach \v [count=\i] in \p {
    \ifnum\i<8
      \pgfmathtruncatemacro{\xv}{{\xs}[\i-1]}
      \ifnum\xv=\v \fill[softblue] (\i-0.45,\yy-0.45) rectangle (\i+0.45,\yy+0.45); \fi
      \draw[inkblue!60] (\i-0.45,\yy-0.45) rectangle (\i+0.45,\yy+0.45);
      \node at (\i,\yy) {\texttt{\v}};
    \else
      \node at (\i+0.3,\yy) {\texttt{\v}};
    \fi
  }
  \draw[inkblue] (7.65,\yy-0.4) -- (7.65,\yy+0.4);
  \foreach \j in \res { \fill[rust] (\j,\yy-0.62) circle (0.08); }
  \node[anchor=west] at (8.9,\yy) {$L=\ell$};
}
\draw[rust,dashed] (4.5,-0.7) -- (4.5,-4.5);
\end{tikzpicture}
\caption{The splice of Lemma~\ref{lem:cross} for $x=0110100$ and $m=4$. Each row is a path $s_1\ldots s_7$ with
$s_8$ after the bar; shaded cells are matches ($s_i=x_i$) and dots are resets. Configuration $e$ (a reset at 3,
$\beta=0$) has $L=5$, configuration $e'$ (no resets, $\beta'=1$) has $L=3$. Taking $e$ up to position 4, a reset
at 4 and $e'$ after it gives a path with exactly $4$ matches.}
\label{fig:splice}
\end{figure}

The path is what a left-to-right greedy scan of $x$ would ask for if it were looking for the word formed by the
values of $s$ at the matches, followed by $s_{n+1}$; Lemma~\ref{lem:words} makes this precise. The point of the
configurations is that their weight is a plain product, so cutting and pasting them is easy.

\subsection{Splicing two configurations}

For $1\le i\le n$ and configurations $e=(d;\beta)$, $e'=(d';\beta')$ put
\[
 \sigma_i(e,e')=(d_1,\ldots,d_{i-1},1,d'_{i+1},\ldots,d'_n;\beta').
\]

\begin{lemma}\label{lem:splice}
If position $i$ is a match of $e$, the path of $\sigma_i(e,e')$ is $s_1(e),\ldots,s_i(e),s_{i+1}(e'),\ldots,
s_{n+1}(e')$.
\end{lemma}

\begin{proof}
Entries $s_j$ with $j>i$ depend only on $d_j,\ldots,d_n,\beta$, which $\sigma_i(e,e')$ takes from $e'$. At $i$ the
reset gives $x_i=s_i(e)$. Below $i$ the rule and the entries $d_j$ are those of $e$, so going down from $i$ the
path agrees with that of $e$.
\end{proof}

\begin{lemma}\label{lem:cross}
If $L(e)\ge m>L(e')$, then $L(\sigma_i(e,e'))=m$ for some $i$.
\end{lemma}

\begin{proof}
For $0\le i\le n$ let $W^{(i)}$ be the string $s_1(e),\ldots,s_i(e),s_{i+1}(e'),\ldots,s_n(e')$ and $c_i$ the number
of $j\le n$ with $W^{(i)}_j=x_j$. Then $c_0=L(e')<m\le L(e)=c_n$, and $W^{(i)}$ differs from $W^{(i-1)}$ only in
position $i$, so $c_i\le c_{i-1}+1$, with equality only if $s_i(e)=x_i$. At the least $i$ with $c_i\ge m$ we have
$c_i=m$ and $s_i(e)=x_i$. By Lemma~\ref{lem:splice} the first $n$ entries of the path of $\sigma_i(e,e')$ are
$W^{(i)}$, so it has exactly $m$ matches.
\end{proof}

\begin{lemma}\label{lem:fibre}
For $0<r\le1$, each $i$ and every function $\varphi\ge0$ of configurations,
\[
 \sum_{e,e'}\nu_r(e)\nu_r(e')\,\varphi(\sigma_i(e,e'))=\frac1r\sum_{e:\,d_i=1}\nu_r(e)\,\varphi(e).
\]
\end{lemma}

\begin{proof}
The pair $(e,e')$ has independent coordinates, and $\sigma_i$ acts coordinate by coordinate: below $i$ it keeps the
coordinate of $e$, above $i$ (and for $\beta$) that of $e'$, and at $i$ it writes~$1$. So $\sigma_i(e,e')$ has
independent coordinates with the laws of $\nu_r$, except that $d_i=1$ surely. That law is $\nu_r$ conditioned on
$d_i=1$, which has density $[d_i=1]/r$ with respect to $\nu_r$.
\end{proof}

\subsection{\texorpdfstring{Many configurations with exactly $m$ matches}{Many configurations with exactly m matches}}

\begin{lemma}\label{lem:G}
If both bits occur fewer than $m$ times in $x$, there is $r\in(0,1)$ with $\nu_r(L=m)\ge1/(8n^2)$.
\end{lemma}

\begin{proof}
Let $F(r)=\nu_r(L\ge m)$, a polynomial in $r$. At $r=0$ there are no resets, the path is constant, and $L$ counts
one bit of $x$, so $F(0)=0$. At $r=1$ every position is a reset and $L=n$, so $F(1)=1$. Choose $r$ with
$F(r)=1/2$. A configuration without resets has $L<m$, so $F(r)\le\sum_i\nu_r(d_i=1)=nr$ and $r\ge1/(2n)$. By
Lemma~\ref{lem:cross}, $[L(e)\ge m]\,[L(e')<m]\le\sum_i[L(\sigma_i(e,e'))=m]$. Weight both sides by
$\nu_r(e)\nu_r(e')$ and sum; by Lemma~\ref{lem:fibre} with $\varphi=[L=m]$,
\[
 \tfrac14=F(r)\bigl(1-F(r)\bigr)\le\frac nr\,\nu_r(L=m).
\]
So $\nu_r(L=m)\ge r/(4n)\ge1/(8n^2)$.
\end{proof}

\subsection{From configurations to words}

For a word $w$ write $t(w)$ for its number of \emph{switches}, the $j$ with $w_j\ne w_{j+1}$.

\begin{lemma}\label{lem:words}
For $0<r\le1$,
\[
 \nu_r(L=m)\ \le\ (1+r)(1-r)^{n-m}\sum_{w\sub x,\ |w|=m}\tfrac12\,r^{t(w)} .
\]
\end{lemma}

\begin{proof}
For a path $s$ let $\ell(s)$ be the list of the values of $s$ at its matches, in order, followed by $s_{n+1}$.
Since the path does not change at misses, $s_i$ is the value at the first match at or after $i$, or $s_{n+1}$ if
there is none.
\begin{enumerate}
\item The path is determined by $\ell(s)$: scanning from the left, $s_i$ is the first entry of $\ell$ not yet
used, and an entry is used up exactly when $s_i=x_i$.
\item The switches of $\ell(s)$ are the matches $i$ with $s_{i+1}\ne s_i$; call their number $a(s)$. (Between two
consecutive matches the path is constant, so consecutive entries of $\ell$ differ exactly when the path changes just
after the earlier match.)
\item A configuration with path $s$ has $\beta=s_{n+1}$, $d_i=0$ at every miss (a reset is a match) and $d_i=1$
at every match where the path switches (otherwise $s_i=s_{i+1}$). The other $d_i$ are free, so the configurations
with path $s$ have total weight at most $\tfrac12r^{a(s)}(1-r)^{n-L}$.
\item If $L=m$ then $\ell(s)=wb$ where $w$, the values of $x$ at the $m$ matches, is a subsequence of $x$.
\end{enumerate}
By 3, $\nu_r(L=m)$ is at most the sum of $\frac12r^{a(s)}(1-r)^{n-m}$ over paths with $m$ matches. By 1, 2 and
4, this is at most the sum of $\frac12r^{t(wb)}(1-r)^{n-m}$ over words $w\sub x$ of length $m$ and bits $b$.
Finally $r^{t(wb)}$ is $r^{t(w)}$ for one choice of $b$ and $r^{t(w)+1}$ for the other.
\end{proof}

\subsection{One distribution for all inputs}

Give each word $w$ of length $m$ the weight
\[
 \mu(w)=\frac1{2m\binom{m-1}{t(w)}} .
\]
There are $2\binom{m-1}{t}$ words with $t$ switches (a first bit and a set of switch positions), for
$t=0,\ldots,m-1$, so $\mu$ is a probability distribution: pick the number of switches uniformly, then the word
uniformly. Since $\binom{m-1}{t}r^t$ is one term of the expansion of $(1+r)^{m-1}$,
\begin{equation}\label{eq:mu}
 \mu(w)\ \ge\ \frac{r^{t(w)}}{2m(1+r)^{m-1}}\qquad(0\le r\le1).
\end{equation}

\begin{proof}[Proof of the upper bound in Theorem~\ref{thm:main}]
Let $G=\max_{0\le r\le1}g(r)$ and $p=1/(8mn^2G)$. If some bit occurs at least $m$ times in $x$, the constant word
of that bit is a subsequence with $\mu=1/(2m)\ge p$, since $G\ge g(0)=1$. Otherwise take $r$ from
Lemma~\ref{lem:G}; by \eqref{eq:mu} and Lemma~\ref{lem:words},
\[
 \mu\{w:w\sub x\}\ \ge\ \frac{1}{m(1+r)^{m-1}}\sum_{w\sub x}\tfrac12r^{t(w)}
 \ \ge\ \frac{\nu_r(L=m)}{m\,g(r)}\ \ge\ \frac1{8mn^2G}=p .
\]
Draw $D=\lceil(n+1)/p\rceil$ words independently from $\mu$. The expected number of inputs containing none of
them is at most $2^n(1-p)^D\le2^ne^{-(n+1)}<1$, so some draw covers every input, and
$H(n,n-m)\le D\le8mn^2(n+1)G+1$.
\end{proof}

\begin{remark}
The weight $\nu_r$ describes the scan run backwards. Run forwards, a word in which each successive bit switches
with probability $r/(1+r)$, scanned greedily against $x$, gives the same paths, and the two weights of a path with
$L$ matches differ by the factor $(1+r)^L(1-r)^{n-L}$, which at $L=m$ is $g(r)$. That is where the
counting value comes from: each word of length $m$ is contained in a fraction $2^{-n}N(n,w)$ of the inputs, and
the bound $N(n,w)\le2^n/g(r)$ of Lemma~\ref{lem:count} is tight on the exponential scale. The universal
distribution $\mu$ is needed because the right $r$ depends on $x$.
\end{remark}

\section{Fourteen words do not suffice}\label{sec:search}

Any cover of length 15 by words of length 10 contains both constant words (the constant inputs contain nothing
else), and these cover exactly the inputs with at least ten equal bits. The other $\sum_{j=6}^{9}\binom{15}{j}=
22{,}880$ inputs must be hit by the nonconstant words, so the claim $H(15,5)\ge15$ says: no twelve nonconstant
words of length 10 hit all of these inputs. Every cover must contain a word with exactly two runs, since the input
$0^91^6$ contains no other nonconstant word of length 10, and there are eighteen two-run words.

The search enumerates the exact set of two-run words in a putative cover, one representative under complement and
reversal (which preserve the subsequence relation, applied to both words), and then decides by branch and bound
whether the remaining inputs can be hit by the remaining budget. A branch fails when some uncovered input has
none of the available words; the pruning uses sets of inputs with pairwise disjoint candidate sets, which need
distinct words, and an exact test when two or three words remain. The run split into two halves of about forty
minutes each on one core and visited $8.1\times10^8$ nodes; both halves end with an exclusion.

A second program, written independently and sharing no code, generates the subsequences of each input from all
$\binom{15}{10}$ position sets (the first uses a dynamic programme), keeps every two-run constraint, and searches
with failure witnesses at every budget, without the disjoint-set pruning or sampling. It excludes covers of total
size 12, 13 and 14 ($4.1\times10^{10}$ recursive calls for size 14). Both programs were also tested against direct
enumeration on all $1.46$ million small set systems built from five columns, and the first was rerun to reproduce
its logged node counts exactly.

For the symmetric case, the computation of version~1 stands: no set of fifteen or fewer words that is closed under
complement and reversal covers length 15. One solver (CP-SAT) found this, a second (Glucose) with an independent
encoding confirmed it, and the second solver's proof of unsatisfiability was verified by the proof checker
drat-trim. The cover of Theorem~\ref{thm:15} is checked by a direct test of all $2^{15}$ inputs in two programs.

\section{Remarks}

The polynomial factor in Theorem~\ref{thm:main} has not been optimised. The analogous question for
\emph{deletion} covering codes, sets of words of length $n$ whose subsequences of length $m$ include every word of
length $m$, is not addressed. Neither is an explicit construction: the covers in Theorem~\ref{thm:main} come from a
random choice.

\paragraph{Verification.} The lower and upper bounds of Theorem~\ref{thm:main}, for all $1\le m\le n$, and the
value $\alpha=2^{5/3}/3$ of Corollary~\ref{cor:alpha} are checked in Lean~4 with Mathlib~\cite{mathlib}, following
the proof above step by step, using only the standard axioms. The existence of $\alpha$ (Fekete's lemma) and the
block argument are checked there too, as in version~1. Theorem~\ref{thm:15} rests on the finite computations of
Section~\ref{sec:search}, which are not in Lean. Everything is at
\url{https://github.com/jvvk/mathematics/tree/main/sixteen-words}.

\paragraph{Related work.} Covering problems with the counting bound as the answer are familiar in the Hamming
metric, where the sphere-covering rate is attained even by linear codes; see Li, Shangguan and Wei~\cite{LSW26} for
a recent generalisation. The nearest rate-distortion relative we know of is the covering of point patterns by
Lapidoth, Mal\"ar and Wang~\cite{LMW11}, where a reconstruction must contain every point of a pattern. Pham, Ta and
Vu~\cite{PTV26} study covering sequences for a fixed number of insertions or deletions.

\paragraph{Acknowledgements.} The question was asked by user45564 on MathOverflow; the earlier bounds and the guess
$\alpha=2^{5/3}/3$ are due to the people named in Section~1, in that thread. The proof of the upper bound in
Theorem~\ref{thm:main} (the backward reset process, the splice and the single distribution $\mu$) and the search
behind $H(15,5)\ge15$ were found by OpenAI's Codex (gpt-6.3-astra) in a session set up by the author, and checked by
a second, separate Codex session, which rewrote the search independently. Anthropic's Claude (Opus~5.6 and 5.5)
ran the literature search, recast the proof in the form given here, wrote the Lean formalisation and the programs
of version~1, and drafted this text. The author takes responsibility for the content.

\bigskip
\noindent Vamshi Jandhyala, London, UK.

\end{document}